\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage{fancyhdr,xcolor}
\usepackage[unicode,bookmarksnumbered=true]{hyperref}
\definecolor{navy}{HTML}{184760}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,
pdftitle={Least denominators of lonely times near dilated arithmetic progressions},
pdfauthor={Luca Pezzullo},
pdfsubject={Number theory. The lonely runner problem},
pdfkeywords={lonely runner conjecture, rational times, least denominator, arithmetic progressions, sieve methods}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb R/\mathbb Z}
\newcommand{\Qset}{\mathcal Q}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ind}{\mathbf{1}}
\DeclareMathOperator{\lcm}{lcm}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\LARGE\bfseries Least denominators of lonely times\\[3pt]
near dilated arithmetic progressions\par}
\vspace{12pt}
{\large Luca Pezzullo\par}
\vspace{4pt}
University of Padova, Italy\\
\href{mailto:luca.pezzullo@unipd.it}{\texttt{luca.pezzullo@unipd.it}}\\[5pt]
December 18, 2026
\end{center}
\vspace{3pt}
\begingroup\small
\noindent\emph{Preface on the use of AI.}
This work was developed with extensive use of OpenAI ChatGPT. AI systems contributed to the mathematical constructions, the proofs and their internal review, the design and execution of computational checks, and the preparation of the English text and \LaTeX{} source. The proofs below do not require any computer calculation.\par
\endgroup

\begin{abstract}
\noindent For a set $V$ of $m-1$ distinct positive integer speeds, let $Q(V)$ be the least denominator of a rational time $t$ satisfying $\|vt\|\ge 1/m$ for every $v\in V$. Fix $b\ge 2$. Among sets obtained by replacing one entry of $\{1,\ldots,m-1\}$ by an integer between $m$ and $m^b$, the maximum of $Q(V)$ has limit superior $1/2$ after division by $m\log m$. If the removed entry is $m-z$ for a fixed $z\ge 2$, the corresponding limit superior is $1/z$. Removing $m-1$ gives a uniform linear bound. More generally, if $V$ differs from $\{D,2D,\ldots,(m-1)D\}$ in at most $\eta_b m/\log m$ entries and $\max V\le Dm^b$, then $Q(V)\ll_b Dm\log m$ for all sufficiently large $m$, uniformly in the positive integer $D$. An exact formula gives examples of order $m\log m$ for $D=1$ and every fixed positive number of replacements.
\end{abstract}
\begingroup\small
\par
\endgroup

\section{Introduction}\label{sec:intro}

Write $\|x\|=\min_{k\in\Z}|x-k|$. Fix an integer $m\ge 4$ and a set $V$ of $m-1$ distinct positive integers. A \emph{lonely time} is a point $t\in\T$ such that
\begin{equation}\label{eq:threshold}
                 \min_{w\in V}\|wt\|\ge \frac1m.
\end{equation}
We call the time \emph{strict} if the inequality is strict. The stationary runner is included in $m$. The lonely runner conjecture predicts the existence of such a time for every $V$ (see the survey of Perarnau and Serra \cite{PS}). Our question is how small a denominator suffices to attain the threshold.

Define
\[
  Q(V)=\min\{q\ge1:\text{some }j\in\Z\text{ with }\gcd(j,q)=1
                      \text{ satisfies \eqref{eq:threshold} at }t=j/q\},
\]
where $q$ is an integer and the minimum of the empty set is $+\infty$. The set of lonely times in $[0,1]$ is a finite union of closed intervals with rational endpoints, possibly including singletons. Consequently, any lonely time implies the existence of a rational one. A time attaining the maximum of $\min_{w\in V}\|wt\|$ is unnecessary here.

Write $[h]=\{1,\ldots,h\}$ and $D[h]=\{D,2D,\ldots,hD\}$ for a positive integer $D$. For $[m-1]$ we have $Q=m$. Indeed, $1/m$ works, whereas every smaller positive denominator is itself a speed. Replacing just one speed can already raise $Q$ considerably. For example,
\[
                 Q(\{1,2,3,4,5,7,24\})=23 .
\]
Section~\ref{sec:exact} proves this without searching through rational times.

\subsection{Main results}

All logarithms are natural. For a fixed real $b\ge2$ and an integer $1\le z\le m-1$, set
\begin{align*}
 V_m(z,w)&=([m-1]\setminus\{m-z\})\cup\{w\},\\
 M_b(m,z)&=\max_{\substack{w\in\Z\\ m\le w\le m^b}}Q(V_m(z,w)),&
 M_b(m)&=\max_{1\le z\le m-1}M_b(m,z).
\end{align*}
Here $z$ is the distance of the deleted entry from $m$.

\begin{theorem}[One replacement]\label{th:sharp}
For every fixed $b\ge2$,
\begin{equation}\label{eq:main}
                 \limsup_{m\to\infty}\frac{M_b(m)}{m\log m}=\frac12.
\end{equation}
For each fixed integer $z\ge2$,
\begin{equation}\label{eq:fixed}
                 \limsup_{m\to\infty}\frac{M_b(m,z)}{m\log m}=\frac1z .
\end{equation}
For all sufficiently large $m$ one has $M_b(m,1)\ll_b m$, and uniformly for $2\le z\le m-1$,
\begin{equation}\label{eq:variable}
                 M_b(m,z)\ll_b m\left(1+\frac{\log m}{z}\right).
\end{equation}
\end{theorem}

Thus along any sequence with $M_b(m,z)/(m\log m)\to 1/2$, the missing entry must eventually be $m-2$. The largest entry $m-1$ can be replaced at linear cost. The proof of this last assertion uses polynomial interpolation.

\begin{theorem}[Several replacements]\label{th:many}
For each fixed real $b\ge2$ there are positive constants $\eta_b,C_b$ and $m_b$ with the following property. Let $m\ge m_b$ and $D\ge1$ be integers and put $r=|V\setminus D[m-1]|$. If
\[
            r\le\eta_b\frac{m}{\log m},\qquad \max V\le Dm^b,
\]
then
\begin{equation}\label{eq:many}
                            Q(V)\le C_b Dm\log m .
\end{equation}
The constants are independent of $D$, and the inserted speeds need not be multiples of $D$.
\end{theorem}

\begin{theorem}[Lower bounds for fixed numbers of replacements]\label{th:fixedr}
For every fixed positive integer $r$ there are sets $V$ for unbounded $m$ with
\[
     |V\setminus[m-1]|=r,\qquad \max V<m^2,\qquad Q(V)\asymp_r m\log m.
\]
\end{theorem}

Theorem~\ref{th:fixedr} gives the order of magnitude in \eqref{eq:many} at $D=1$ for each fixed $r$. Its implied lower constant depends on $r$. For $r$ increasing with $m$ we make no corresponding uniform lower-bound claim.

\subsection{Related results and the role of the denominator}

Goddyn and Wong \cite[Theorem 2.3]{GW} characterized equality in the lonely runner bound when a single speed is multiplied by an integer. Zhang \cite[Theorems 1.2 and 1.4]{Z} classified tight one-entry modifications and proved a limit superior of $1/2$ on the scale $m\log m$ for the \emph{largest speed} in those tight sets. His primorial construction in \cite[Section 4]{Z} exploits the absence of small coprime integers. The same arithmetic phenomenon appears here. The quantity in \eqref{eq:main} is the \emph{least denominator of a time} over all one-entry modifications of polynomial height. In our lower-bound examples the added speed is quadratic in $m$ and a strict time exists.

Two earlier arguments are particularly relevant. The interval description in \cite[Proposition 2.6]{Z} concerns the strict inequalities after a single deletion. We use its geometry with the boundary included and with several simultaneous deletions. The modular inverse construction for a well-separated deletion is Zhang's rational witness \cite[Theorem 2.9]{Z}. The additional issue is to retain a witness after inserting new speeds.

Alvarez \cite{A} gives a classification at step one, including strictness outside the equality cases, for $256r\le m$ with no height restriction. Dumitru and Nacu \cite[Theorem 1.3 and Section 8]{DN} treat steps one and two, a positive proportion of replacements and height at most $7m/3$. They match missing entries to multiples and use families of rational grids. We use a related matching for arbitrary $D$, and control how often an inserted speed can obstruct the denominators on these grids. None of these classification or existence results is needed as an assumption.

\subsection{Outline}

Section~\ref{sec:exact} determines $Q$ exactly for a family of modified progressions and proves Theorem~\ref{th:fixedr}. Section~\ref{sec:grids} constructs sets of candidate denominators, with a bound on how many can divide any fixed nonzero integer of polynomial size. Section~\ref{sec:single} proves Theorem~\ref{th:sharp}. The main distinction is between a bounded and an unbounded distance $z$ from the endpoint. Sections~\ref{sec:matching} and \ref{sec:many} handle simultaneous replacements. In the latter argument divisibility alone cannot handle a zero right-hand side. We use the translations by multiples of $1/D$ to deal with this obstruction.
\section{An exact formula for the least denominator}\label{sec:exact}

For this section $D=1$. Suppose the set $S$ of missing speeds satisfies
\begin{equation}\label{eq:holes}
 S\subset(m/2,m)\cap\Z,\qquad
                  \gcd(a,a')>1\quad(a,a'\in S,\ a\ne a').
\end{equation}
The second condition will ensure that a particular speed detecting a boundary of a feasible interval is still present. For $a\in S$ put
\[
  z_a=m-a,\qquad v_a=\min\{v\ge z_a:v\in\Z,\ \gcd(v,a)=1\}.
\]
In particular $v_a\le a-1$, since $z_a<a$.

\begin{lemma}[Intervals with the endpoints included]\label{lem:intervals}
Suppose $\|wt\|\ge 1/m$ for every $w\in[m-1]\setminus S$. Then either $t=j/m$ modulo one with $\gcd(j,m)=1$, or there is a unique $a\in S$ with $\|at\|<1/m$. In the second case, after a possible change of sign and addition of an integer,
\begin{equation}\label{eq:intervals}
  t=\frac{i+\epsilon}{a},\qquad \gcd(i,a)=1,\qquad
  0\le\epsilon<\frac1m,\qquad \epsilon\le \frac{z_a}{mv},
\end{equation}
where $v$ is the unique integer in $[z_a,m-1]$ satisfying $iv\equiv-1\pmod a$.
Conversely, \eqref{eq:intervals} implies $\|wt\|\ge 1/m$ for every $w\in[m-1]\setminus\{a\}$. If the last inequality in \eqref{eq:intervals} is strict, all these distances are strictly greater than $1/m$.
\end{lemma}

\begin{proof}
If all speeds in $[m-1]$ satisfy the threshold, the $m$ points $0,t,\ldots,(m-1)t$ on the circle have pairwise distances at least $1/m$. Their successive gaps sum to one, so the points are equally spaced and $t$ is a generator of the grid of order $m$.

Otherwise take a violated speed $a\in S$ and choose the sign so that $at=i+\epsilon$ with $0\le\epsilon<1/m$. If $d=\gcd(i,a)>1$, the retained speed $a/d\le m/2$ has distance at most $\epsilon/d$, a contradiction. The interval $[z_a,m-1]$ contains exactly $a$ integers. The representative $v$ specified in the statement is coprime to $a$ and belongs to the retained set by \eqref{eq:holes}. Since $v\epsilon<1$ and $a>m/2\ge2$,
\[
                    \|vt\|=\frac{1-v\epsilon}{a}.
\]
This is at least $1/m$ precisely when $\epsilon\le z_a/(mv)$.

For the converse, the only multiple of $a$ in $[m-1]$ is $a$. If $iw$ has residue between $1$ and $a-2$, adding $w\epsilon<1$ leaves the resulting number at distance at least one from $a\Z$. Thus $\|wt\|\ge1/a>1/m$. For residue $-1$, the largest possible $w$ is $v$, and the asserted inequality follows as above. This also proves uniqueness.
\end{proof}

\begin{proposition}[A distinguished missing speed]\label{prop:formula}
Let $2\le z<a$, $z\mid a$ and $m=a+z$. Assume \eqref{eq:holes}, $a\in S$, and $v_{a'}>2z_{a'}$ for all $a'\in S\setminus\{a\}$. Take
\begin{equation}\label{eq:family}
 V=([m-1]\setminus S)\ \cup\ \{ma/z\}\
                       \cup\ \{2a':a'\in S\setminus\{a\}\}.
\end{equation}
Then
\begin{equation}\label{eq:formula}
                       Q(V)=v_a+a\ceil{v_a/z}.
\end{equation}
A strict time attains this denominator.
\end{proposition}

\begin{proof}
The inserted speed $u=ma/z$ is a multiple of both $m$ and $a$, and $u\ge 2m$. All other insertions are distinct and lie strictly between $m$ and $2m$.

\emph{Lower bound.}
The times $j/m$ are excluded by $u$. If a speed $a'\ne a$ is violated in Lemma~\ref{lem:intervals}, its parameter satisfies
\[
      2\epsilon\le \frac{2z_{a'}}{mv_{a'}}<\frac1m,
\]
contradicting the condition for $2a'$. Thus only $a$ can be violated, and $\epsilon=0$ is impossible since $a\mid u$.

Write the signed time in lowest terms as $j/q$ and put $k=aj-iq$. Then $k=q\epsilon$ is a positive integer. With $v$ as in Lemma~\ref{lem:intervals}, we obtain
\[
              q\ge \frac{kmv}{z},\qquad q\equiv kv\pmod a .
\]
The congruence follows by multiplying $aj=iq+k$ by $v$. Writing $q=kv+ah$ and using $m=a+z$ gives $h\ge kv/z$. Since $k\ge1$ and $v\ge v_a$, this proves the required lower bound.

\emph{Attainment.}
Set $v=v_a$, $q=v+a\ceil{v/z}$ and take $1\le i<a$ with $iv\equiv-1\pmod a$. Then $j=(iq+1)/a$ is an integer and $aj-iq=1$ implies $\gcd(j,q)=1$. As $z\mid a$, $z\ge2$ and $\gcd(v,a)=1$, we have $v>z$ and $v/z\notin\Z$. In particular,
\[
       q>m+a,\qquad q>mv/z,\qquad
       q\le a-1+a^2/z<m^2/z .
\]
The first bound uses $\ceil{v/z}\ge2$ and the third uses $v\le a-1$ and $z\mid a$. The time $t=j/q=(i+1/q)/a$ satisfies the strict version of \eqref{eq:intervals}. The fractional part of $ut$ is $m/(zq)$, which lies strictly between $1/m$ and $1/v\le 1/2$.

Finally, $a<2a'<3a$ for $a'\in S\setminus\{a\}$, as $z\le a/2$. The only multiple of $a$ in this interval is $2a$, so $a\nmid 2a'$. Since $a$ and $a'$ share a factor, $2a'i$ has distance at least two from $a\Z$. Consequently
\[
     \|2a't\|\ge\frac{2-2a'/q}{a}>
               \frac{2-2m/(m+a)}{a}=\frac2{m+a}>\frac1m .
\]
This verifies all the inserted speeds.
\end{proof}

\subsection{Two examples}

At $m=8$ take $S=\{6\}$ and $z=2$. Then $v_6=5$, $u=24$, and \eqref{eq:formula} gives $5+6\cdot3=23$. The time $4/23$ gives distances with numerators $4,8,11,7,3,5,4$ in increasing order of the speeds, all over $23$. In the second row of Table~\ref{tab:two}, no integer between $4$ and $8$ is coprime to $70$, so doubling $70$ prevents this deletion from supplying a second interval of feasible times. Here $v_{72}=5$.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}rccccr@{}}
\toprule
$m$ & $S$ & Inserted speeds & $t$ & $\min_{w\in V}\|wt\|-1/m$ & $Q(V)$\\
\midrule
$8$ & $\{6\}$ & $\{24\}$ & $4/23$ & $1/184$ & $23$\\
$74$ & $\{70,72\}$ & $\{140,2664\}$ & $132/221$ & $1/16354$ & $221$\\
\bottomrule
\end{tabular}
\caption{Least denominators given by Proposition~\ref{prop:formula}.}
\label{tab:two}
\end{table}

\subsection{Families with prescribed numbers of replacements}

We use the prime number theorem in the forms
\begin{equation}\label{eq:pnt}
 \theta(y)=\sum_{p\le y}\log p\sim y,\qquad
 \psi(y)=\log\lcm(1,\ldots,\floor y)\sim y ,
\end{equation}
where $p$ runs over primes. See \cite[Eq.~25.16.3]{DLMF} for the second form. The difference is $O(\sqrt y\,\log y)$, since each prime $p\le\sqrt y$ accounts for at most $\log y$ in higher powers. In particular the least prime exceeding $y$ is $(1+o(1))y$.

\begin{proof}[Proof of Theorem~\ref{th:fixedr} and the lower bounds in Theorem~\ref{th:sharp}]
For the one-entry lower bound, fix $z\ge2$, take integers $Y\ge2z$ tending to infinity and set
\[
             a=\lcm(1,\ldots,Y),\qquad m=a+z,\qquad S=\{a\}.
\]
Then $v_a$ is the first prime greater than $Y$. Indeed, every integer at least two coprime to $a$ has all its prime factors above $Y$. By \eqref{eq:pnt}, $v_a\sim Y\sim\log m$. Proposition~\ref{prop:formula} gives
\[
            Q(V)=\left(\frac1z+o(1)\right)m\log m,\qquad
            \max V=ma/z<m^2 .
\]
Taking $z=2$ also gives the lower bound in \eqref{eq:main}.

For general fixed $r$, put $d_1=2$ and define
\[
        d_{h+1}=d_h+\lcm(1,\ldots,2d_h)\quad(1\le h<r).
\]
Use the preceding $a,m$ with $z=d_r$ and let $S=\{m-d_h:1\le h\le r\}$. All these speeds are even and exceed $m/2$. For $h<r$, the integer $\lcm(1,\ldots,2d_h)$ divides $a$ and every increment $d_{i+1}-d_i$ for $h\le i<r$. It therefore divides $m-d_h=a+z-d_h$. No integer from $d_h$ through $2d_h$ is coprime to $m-d_h$. This verifies the remaining hypothesis of Proposition~\ref{prop:formula}. Formula~\eqref{eq:formula} again gives $Q(V)\sim m\log m/d_r$, as claimed.
\end{proof}
\section{Choosing denominators with few divisibility conflicts}\label{sec:grids}

Fix $a\in[m-1]$ and write $z=m-a$. For any $q>m$ coprime to $a$ let
\begin{equation}\label{eq:inverse}
        1\le j<q,\qquad aj\equiv1\pmod q,\qquad i=(aj-1)/q .
\end{equation}
The associated time $j/q$ is reduced and
\[
               \frac jq=\frac{i+1/q}{a}.
\]
We first record which of these times work on every original speed except $a$.

\begin{lemma}[Two choices of grid]\label{lem:geometry}
Suppose \eqref{eq:inverse} holds. Either of the following conditions suffices for
\begin{equation}\label{eq:core}
          \|aj/q\|<1/m,\qquad \|wj/q\|>1/m
                        \quad(w\in[m-1]\setminus\{a\}).
\end{equation}
\begin{enumerate}
\item[(i)] $m+a\le q<2m$.
\item[(ii)] $a>m/2$ and $q=ca+v$ for integers $c,v$ with $z\le v<a$ and $v<cz$.
\end{enumerate}
\end{lemma}

\begin{proof}
The first inequality is immediate. Under (i), the residues $0,1,-1$ of $wj$ modulo $q$ would force $w\equiv0,a,-a\pmod q$, respectively. All are excluded since $q-a\ge m$. The distance is at least $2/q>1/m$.

For (ii), note that $iv\equiv-1\pmod a$, $\gcd(i,a)=1$, and $mv<zq$ is equivalent to $v<cz$. Apply the converse of Lemma~\ref{lem:intervals} with $S=\{a\}$ and $\epsilon=1/q$.
\end{proof}

A speed $w$ that fails the strict test at $j/q$ has $wj\equiv s\pmod q$ for an integer $s$ with $|s|\le q/m$. By \eqref{eq:inverse},
\begin{equation}\label{eq:divisibility}
                          q\mid w-sa .
\end{equation}
For $w\ne sa$, this makes it useful to choose many denominators with the property that few divide any individual integer of bounded size. We give two elementary ways to do this.

\subsection{Long intervals}

\begin{lemma}[An interval sieve]\label{lem:sieve}
Let $X$ be sufficiently large. Every half-open interval of length $L\ge X/2048$ contains $\gg L/\log X$ integers having no prime factor at most $Y=X^{1/132}$. The implied constant is absolute.
\end{lemma}

\begin{proof}
Here are details to make the uniformity in the location of the interval explicit. For $y\ge2$,
\begin{equation}\label{eq:primeproduct}
  \sum_{p\le y}\frac{\log p}{p}\le2\log y,\qquad
  \prod_{p\le y}(1-1/p)^{-1}\le2+16\log y .
\end{equation}
Indeed, $\log(\floor y!)\ge\sum_{p\le y}\floor{y/p}\log p$ and $\floor{y/p}\ge y/(2p)$. For the product, expand the geometric series and give each positive integer $n$ with all its prime factors at most $y$ weight $1/n$. After normalizing these weights, the mean of $\log n$ is $\sum_{p\le y}\log p/(p-1)\le4\log y$. At least half the total weight therefore comes from $n\le y^8$, where the sum of the weights is at most $1+8\log y$.

Put $Y_h=Y^{2^{-h}}$ and group the primes in $(Y_{h+1},Y_h]$ for $h\ge0$ with $Y_h\ge2$. The sum of the reciprocals of the primes in each group is at most four, by the first inequality of \eqref{eq:primeproduct} and $\log p>\frac12\log Y_h$. For a given integer let $n_h$ count its distinct prime divisors in group $h$. Set $k_h=30+2h$ and write
\[
 I_h=\ind_{\{n_h=0\}},\qquad
 U_h=\sum_{d=0}^{k_h}(-1)^d\binom{n_h}d,\qquad
 R_h=\binom{n_h}{k_h+1}.
\]
The alternating binomial sums give $0\le I_h\le U_h$ and $U_h-I_h\le R_h$. Telescoping the product difference yields
\[
           \prod_h I_h\ \ge\ F:=\prod_h U_h-\sum_h R_h\prod_{l\ne h}U_l .
\]

First evaluate $F$ in a model of independent divisibility events, with probability $1/p$ for prime $p$. We have $\E U_h\ge\E I_h\ge e^{-8}$ by $-\log(1-1/p)\le2/p$, and $\E R_h\le4^{k_h+1}/(k_h+1)!$. In particular
\[
   \sum_h\frac{\E R_h}{\E U_h}
       \le e^8\frac{4^{31}}{31!}\frac{50}{49}<\frac12,
\]
since successive terms have ratio at most $16/(32\cdot33)<1/50$. Independence across the groups now gives
\[
                  \E F\ge \frac12\prod_{p\le Y}(1-1/p)\gg 1/\log X .
\]

In the expansion of $F$ in indicators of squarefree divisibility $d\mid n$, each divisor occurs at most once with coefficient $1$ or $-1$. Indeed, it determines its intersection with each group, and at most one group can have more than $k_h$ factors. Moreover
\[
            d\le Y^{\sum_{h\ge0}(31+2h)2^{-h}}=Y^{66}=\sqrt X .
\]
Each indicator sums to $L/d$ with error at most one on the interval. Its independent-model mean is $1/d$. Thus the sum of $F$ is at least $L\E F-\sqrt X$, which proves the assertion.
\end{proof}

\subsection{Short intervals}

Fix an integer $B_0\ge6$ for the rest of this section and set $\xi=1/(10B_0)$. We require a bound on the number of divisors drawn from a specified set, for integers of absolute value at most $m^{B_0}$.

\begin{lemma}[Small pairwise common divisors]\label{lem:pair}
Let $\Qset$ be a collection of distinct integers exceeding $m$ such that $\gcd(q,q')\le m^{2\xi}$ for $q\ne q'$ in $\Qset$. Every integer $N$ with $0<|N|\le m^{B_0}$ is divisible by fewer than $2B_0$ members of $\Qset$.
\end{lemma}

\begin{proof}
For $h=2B_0$ distinct members, the least common multiple is at least their product divided by the product of their pairwise greatest common divisors. For each prime, after ordering the valuations decreasingly, the pairwise minima already count each valuation after the first at least once. The least common multiple thus exceeds $m^{h-2\xi\binom h2}>m^{B_0}$.
\end{proof}

The lemma applies to denominators $q=ca+v$ with distinct reduced ratios $v/c$ if $c,v$ are sufficiently small. Indeed,
\begin{equation}\label{eq:cross}
            \gcd(q,q')\le |cq'-c'q|=|cv'-c'v|
\end{equation}
whenever the expression on the right is nonzero. We will also use this observation with a sharper choice of primes in Section~\ref{sec:single}.

\subsection{A uniform selection lemma}

\begin{lemma}\label{lem:selection}
For $m$ sufficiently large in terms of $B_0$, take one of the following ranges.
\begin{enumerate}
\item[(i)] If $z\ge m/512$, set $C=1$, $X=m$ and use
\begin{equation}\label{eq:far}
                     2m-m/1024<q\le 2m-m/2048 .
\end{equation}
\item[(ii)] If $z<m/512$, let $C\ge64$ be any integer with
\[
                        128\log m\le X=Cz\le m/8
\]
and use
\begin{equation}\label{eq:near}
             q=ca+v,\qquad C\le c\le2C,\qquad X/8<v\le X/4
\end{equation}
with $c,v$ integers.
\end{enumerate}
There is a set $\Qset_a$ in the indicated range, consisting of integers coprime to $a$ that satisfy Lemma~\ref{lem:geometry}, such that
\begin{equation}\label{eq:two}
 |\Qset_a|\ge\gamma\,\frac{CX}{\log X},\qquad
 \#\{q\in\Qset_a:q\mid N\}\le J
                 \quad(0<|N|\le m^{B_0}).
\end{equation}
Here $\gamma>0$ is absolute and $J$ depends only on $B_0$. Every selected $q$ satisfies $m<q<2Cm$.
\end{lemma}

\begin{proof}
In (i) we have $q>m+a$. In (ii) we have $z<v<a$, $v<cz$, and
\[
                       (c-1)m<q<cm,
\]
because $cz\le2X\le m/4$. The intervals for different values of $c$ are disjoint.

Suppose first that $X\ge m^\xi$. Use Lemma~\ref{lem:sieve} on \eqref{eq:far} or on each interval of \eqref{eq:near} separately. In each interval we obtain $\gg X/\log X$ integers free of prime factors at most $Y=X^{1/132}$. At most $132/\xi$ primes larger than $Y$ divide $a$. Each eliminates at most $1+X/Y$ candidates, so the loss is $o(X/\log X)$ uniformly in the parameters, with $B_0$ fixed. The remaining integers are coprime to $a$. Any $N$ in \eqref{eq:two} has at most $132 B_0/\xi$ prime factors above $Y$, counted with multiplicity. There are at most $2^{132B_0/\xi}$ divisors composed of these factors.

If $X<m^\xi$, we are in (ii). For each $c$, take primes $v$ in \eqref{eq:near} that do not divide $ac$. By \eqref{eq:pnt} the available logarithmic weight before exclusions is at least $X/32$ for large $m$. Primes dividing $ac$ have weight at most $2\log m\le X/64$, since $c\le2C\le m$. We retain at least $X/(64\log X)$ choices for each $c$. The ratios $v/c$ are reduced and distinct, so the right side of \eqref{eq:cross} is positive and at most $X^2$, using $C\le X$. Lemma~\ref{lem:pair} supplies the second bound. Both arguments allow a common absolute lower constant $\gamma$ after enlarging the threshold for $m$.
\end{proof}
\section{The sharp limit superior for one replacement}\label{sec:single}

Write $a=m-z$ and let $w$ be the inserted speed, with $m\le w\le m^b$. If $m\nmid w$, the time $1/m$ already works. We may therefore assume throughout this section that $m\mid w$. We fix
\[
                        B_0=\max(6,\ceil b+3).
\]
In each application of \eqref{eq:divisibility} below, $|s|=O(\log m)$, so $|w-sa|\le m^{B_0}$ for sufficiently large $m$.

\subsection{A bound uniform in the deleted entry}

If $z\ge m/512$, use Lemma~\ref{lem:selection}(i). An obstruction requires $|s|\le1$, and $w-sa\ne0$ since $w\ge m>a$. Thus at most $3J$ denominators fail. This gives a strict time of denominator less than $2m$ for large $m$.

If $z<m/512$, set
\[
             C=\max\{64,\ceil{128\log m/z}\},\qquad X=Cz .
\]
Then $128\log m\le X\le m/8$ for all sufficiently large $m$. In fact $64z<m/8$ and $z\ceil{128\log m/z}<128\log m+z$. In Lemma~\ref{lem:selection}(ii) an obstruction requires $|s|\le2C$. If $w=sa$ then $s>0$ and $m\mid sz$, contradicting $0<sz\le 2X\le m/4$. The number of obstructed denominators is at most $(4C+1)J$. This is smaller than $\gamma CX/\log X$ for large $m$, uniformly since $X\ge128\log m$. This proves \eqref{eq:variable} for $z\ge2$ and gives the preliminary bound $O_b(m\log m)$ for $z=1$.

\subsection{A fixed distance of at least two}

Fix $z\ge2$ and $0<\eps<1$. Put $L=\log m$. Choose integers $c$ and primes $v$ satisfying
\begin{equation}\label{eq:window}
   \frac{(1+\eps)L}{z}\le c\le \frac{(1+2\eps)L}{z},\qquad
   \frac{\eps L}{4}<v\le(1+\eps/2)L,\qquad v\nmid ac .
\end{equation}
For each $c$ the primes in this interval have total logarithmic weight $(1+\eps/4+o(1))L$. The primes dividing $ac$ have weight at most $\log(ac)\le L+O_z(\log L)$. Thus for each $c$ there are $\gg_{\eps,z} L/\log L$ choices left. The use of an interval of length slightly greater than $\log m$ is what determines the leading constant.

For large $m$ we have $z\le v<a$ and $v<cz$. The denominators $q=ca+v$ are distinct, coprime to $a$ and satisfy Lemma~\ref{lem:geometry}(ii). There are $\gg_{\eps,z} L^2/\log L$ of them. Since $v$ is prime and $v\nmid c$, the ratios $v/c$ are reduced and distinct. Thus \eqref{eq:cross} bounds the pairwise greatest common divisors by $O_{\eps,z}(L^2)\le m^{2\xi}$. An obstruction requires $|s|\le (1+2\eps)L/z$, and $w=sa$ is impossible since it would imply $m\mid sz$ with $0<sz<m$. By Lemma~\ref{lem:pair}, all the $O_{\eps,z}(L)$ possible values of $s$ together eliminate only $O_{b,\eps,z}(L)$ denominators. A surviving one gives
\[
                       Q(V_m(z,w))\le\frac{1+2\eps}{z}\,m\log m .
\]
This estimate is uniform in $w$. Letting $\eps$ decrease to zero and using Section~\ref{sec:exact} proves \eqref{eq:fixed}.

\subsection{The last entry}

When $z=1$, the single choice $v=1$ in Lemma~\ref{lem:geometry}(ii) is available for every $a=m-1$. We show that only boundedly many values of $c$ are needed. The key is that congruences at $ca+1$ can be read as constraints at the rational point $-1/c$.

\begin{lemma}[Interpolation]\label{lem:interpolation}
Fix a positive integer $d$ and $B>0$. There are integers $C_0$ and $a_0$, depending only on $d,B$, such that the following holds for every $a\ge a_0$. If $a,k$ are integers with $1\le k\le B a^{d-1}$ and $a+1\mid k$, then some integer $2\le c\le C_0$ satisfies
\[
             k\not\equiv s\pmod{ca+1}
                    \quad\text{for all integers }s\text{ with }|s|<c .
\]
\end{lemma}

\begin{proof}
Suppose otherwise. For each integer $\nu\ge d+1$ we can choose $a=a_\nu\ge\nu$ and $k=k_\nu$ satisfying the hypotheses, with a residue $s_c$ of absolute value less than $c$ for each $2\le c\le\nu$. On an infinite subsequence the residues for $c=2,\ldots,d+1$ are fixed. Let $P\in\mathbb Q[X]$ of degree at most $d-1$ interpolate $P(-1/c)=s_c$ at those $d$ nodes. Choose an integer $H>0$ with $HP\in\Z[X]$.

For each of those $c$, the integer $ca+1$ divides $H(k-P(a))$. Indeed, $c$ is invertible modulo $ca+1$, so evaluation of the integral polynomial $HP$ at $a$ modulo $ca+1$ gives $Hs_c$. Also
\[
                \gcd(ca+1,c'a+1)\mid |c-c'|\qquad(c\ne c').
\]
The product-over-pairs inequality from Lemma~\ref{lem:pair} shows that the least common multiple of the $d$ moduli is $\gg_d a^d$. Since $H(k-P(a))=O_{P,H,B}(a^{d-1})$, it must vanish along the subsequence for all sufficiently large $a$. Hence $k=P(a)$ there. In particular $a+1$ divides the fixed integer $HP(-1)$ for arbitrarily large $a$, so $P(-1)=0$.

Now fix an integer $c\ge2$. Eventually $\nu\ge c$, so the residue at $c$ is defined. On a further subsequence, which may depend on $c$, it takes a fixed value $s$ since $|s|<c$. The integer $ca+1$ then divides the fixed integer
\[
                         Hc^{d-1}\big(P(-1/c)-s\big),
\]
by reducing $Hc^{d-1}(P(a)-s)$ modulo $ca+1$. Thus $P(-1/c)=s\in\Z$. The sequence of these integers converges to $P(0)$ as $c\to\infty$ and is therefore eventually constant. A polynomial constant at infinitely many distinct points is constant. Since $P(-1)=0$, this contradicts $k=P(a)>0$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:sharp}]
For $a=m-1$ and $a\nmid w$, the time $1/a$ is strict. Otherwise write $w=ka$. Since $m\mid w$ and $\gcd(a,m)=1$, we have $a+1\mid k$. Take $d=\ceil b$ and $B=2^d$, so that $k\le B a^{d-1}$. Choose $c$ by Lemma~\ref{lem:interpolation}, put $q=ca+1$ and take $j$ as in \eqref{eq:inverse}. The retained speeds are strict by Lemma~\ref{lem:geometry}(ii). Since $wj\equiv k\pmod q$ and $q/m<c$, failure at $w$ would require precisely one of the excluded residues. This gives $Q\le C_0m$.

Finally \eqref{eq:variable} gives $M_b(m,z)=o(m\log m)$ along every sequence with $z\to\infty$. If the upper bound in \eqref{eq:main} failed, we could choose maximizing indices along a violating subsequence. Passing to a further subsequence, the indices would tend to infinity or be constant. The former case is excluded by the uniform estimate, and the latter by the linear bound at $z=1$ and \eqref{eq:fixed} for $z\ge2$. The lower bound was proved in Section~\ref{sec:exact}.
\end{proof}
\section{Matching missing entries to inserted speeds}\label{sec:matching}

We now turn to Theorem~\ref{th:many}. Call $a\in[m-1]$ a \emph{hole} if $Da\notin V$, and call a speed in $V\setminus D[m-1]$ an \emph{extra}. There are $r$ of each. We seek a time of the form
\begin{equation}\label{eq:time}
            t=\frac{\ell+j/q}{D},\qquad 0\le\ell<D,\quad \ell\in\Z,
\end{equation}
where $j$ is chosen by \eqref{eq:inverse} for a suitable hole $a$. By \eqref{eq:core}, every retained speed is then strict for every $\ell$. Each extra $w$ will be written in lowest terms as
\begin{equation}\label{eq:units}
                  \frac{w}{D}=\frac AB,\qquad B\mid D .
\end{equation}
The translation $\ell$ affects only the extras with $B>1$.

\subsection{The choice of a hole}

For a hole $a'=m-d$ choose, if possible, one extra of the form
\begin{equation}\label{eq:match}
              D h(m-d),\qquad h\in\Z,\qquad h\ge2,\qquad hd\le m/2 .
\end{equation}
Call it the partner of $a'$. The intervals $[(h-1/2)m,hm)$ containing $h(m-d)$ are disjoint for different $h$, and for a fixed $h$ the extra determines $d$. Thus the chosen partners are distinct. No partner is divisible by $Dm$, since $0<hd<m$.

Let $\mathcal G$ be the set of holes without a partner, and put $g=|\mathcal G|$. Exactly $g$ extras remain unassigned, including all those with $B>1$. If $g=0$, then every speed is a multiple of $D$ and none is divisible by $Dm$, so $1/(Dm)$ works. This covers $r=0$ as well. Assume henceforth that $g>0$.

For $a\in\mathcal G$, let $\mathcal R_a$ consist of the extras \eqref{eq:units} satisfying
\begin{equation}\label{eq:relevant}
             B>1,\qquad A=ka\text{ for some }k\in\Z,\qquad
                            k-A/m<2B .
\end{equation}
Define $p_a=\prod_{w\in\mathcal R_a}(1-1/B)$, with the factor for each $w$ evaluated at its own reduced denominator.

\begin{lemma}\label{lem:goodhole}
At least $g/2$ of the holes $a\in\mathcal G$ satisfy
\begin{equation}\label{eq:admissible}
                     p_a\ge p_*:=e^{-8},\qquad z=m-a\ge g/4 .
\end{equation}
\end{lemma}

\begin{proof}
For each extra with $B>1$, every relevant $k$ lies in $(A/m,A/m+2B)$ and is coprime to $B$. Each $k$ determines at most one $a$. The interval contains at most $2\varphi(B)$ integers coprime to $B$, where $\varphi$ is Euler's totient. As $\varphi(B)\le B-1$ and $\log(B/(B-1))\le1/(B-1)$,
\[
                     \sum_{a\in\mathcal G}-\log p_a\le 2g .
\]
At most $g/4$ holes fail the first test, and at most $g/4$ fail the second since their distances from $m$ are distinct positive integers.
\end{proof}

\subsection{When the divisibility constraint vanishes}

Fix a hole as in Lemma~\ref{lem:goodhole}. Use $q\in\Qset_a$ as in Lemma~\ref{lem:selection}, with $C$ in case (ii) to be specified later. An extra fails the strict test at \eqref{eq:time} exactly when, for some $n\in\Z$,
\begin{equation}\label{eq:failure}
              s=A(j+\ell q)-nBq,\qquad |s|\le Bq/m .
\end{equation}
Multiplying by $a$ shows that
\begin{equation}\label{eq:res}
                              q\mid A-sa .
\end{equation}
Conversely, given $q$ and an integer $s$ satisfying \eqref{eq:res}, we have $q\mid s-Aj$, and the equality in \eqref{eq:failure} is equivalent to
\begin{equation}\label{eq:class}
                    A\ell\equiv (s-Aj)/q\pmod B .
\end{equation}
Since $\gcd(A,B)=1$ and $B\mid D$, it specifies one class modulo $B$ and has probability $1/B$ for uniform $\ell$ in \eqref{eq:time}. The quotient in \eqref{eq:class} is taken in $\Z$ before reduction modulo $B$, even when $\gcd(q,B)>1$.

\begin{lemma}\label{lem:zero}
If \eqref{eq:failure} holds with $A=sa$, then $w\in\mathcal R_a$ and $B\mid i+a\ell$, where $i$ is as in \eqref{eq:inverse}. For each fixed $q$, a fraction at least $p_a$ of the translations avoids all failures with $A=sa$ simultaneously.
\end{lemma}

\begin{proof}
Put $k=s=A/a>0$. In range (i), $k\le Bq/m<2B$. In range (ii), $k<Bc$ and
\[
                  k-A/m=kz/m<Bcz/m\le B/4 .
\]
If $B=1$, the first range would give $k=1$, the missing speed. In the second range $k=1$ is again impossible, and $k\ge2$ would give a partner since $kz<m/2$. This contradicts $a\in\mathcal G$. For $B>1$ both ranges imply \eqref{eq:relevant}. Now
\[
                  A(j+\ell q)-k=kq(i+a\ell)
\]
and $\gcd(k,B)=1$, giving the claimed divisibility.

It suffices to avoid $B\mid i+a\ell$ for every $w\in\mathcal R_a$. For such $w$, $\gcd(a,B)=1$. For each prime $p$ dividing one of the denominators $B$, let $p^e$ be the exact power dividing $D$. The residues of $i+a\ell$ modulo the different $p^e$ are independent and uniform by the Chinese remainder theorem. Their $p$-adic valuations truncated at $e$ are therefore independent, with the zero residue assigned valuation $e$.

Each favorable event $B\nmid i+a\ell$ has probability $1-1/B$, and its indicator is decreasing in each of these valuations. For clarity, two decreasing functions $f,g$ of a single random variable $U$ satisfy
\[
     2\operatorname{Cov}(f(U),g(U))
      =\E[(f(U)-f(U'))(g(U)-g(U'))]\ge0
\]
for an independent copy $U'$. The same inequality for independent coordinates follows by conditioning on the last coordinate and applying induction, since the conditional means remain decreasing. Products of decreasing indicators are decreasing, so iteration bounds the probability of the intersection below by $p_a$. This argument allows repeated denominators and shared prime factors.
\end{proof}

\subsection{Partners that cannot cause failure}

If $z$ is small, there may be many more extras than available denominators. In that case most assigned partners can be excluded before we count divisibility conflicts.

\begin{lemma}\label{lem:partners}
In range (ii) of Lemma~\ref{lem:selection}, no partner $Du$ with $u=h(m-d)$ and $d\ge z$ causes \eqref{eq:failure}. Thus at most $\min(r,5z)$ extras need to be tested in this range.
\end{lemma}

\begin{proof}
Here $A=u$, $B=1$. Necessarily $d>z$, since $a$ has no partner. If \eqref{eq:failure} holds, \eqref{eq:res} yields
\[
               u=\lambda q+sa=Ha+\lambda v,\qquad
                     H=\lambda c+s,\quad \lambda\in\Z .
\]
Since $|s|\le q/m<c$, a negative $\lambda$ makes $u<0$. The case $\lambda=0$ is excluded by Lemma~\ref{lem:zero}. Thus $\lambda>0$ and $u\le ha$ gives $H\le h-1$. We also have $\lambda c=H-s<h-1+c$. By $v\le Cz/4\le cz/4$,
\[
 \begin{aligned}
 u&\le (h-1)(m-z)+(h-1+c)z/4\\
  &\le (h-1)m+cz/4 < (h-1/2)m ,
 \end{aligned}
\]
contrary to \eqref{eq:match}, since $cz\le m/4$. The extras still to be tested are the $g\le4z$ unassigned ones and at most $z-1$ assigned partners with $d<z$.
\end{proof}

\section{Proof of the uniform bound}\label{sec:many}

\begin{proof}[Proof of Theorem~\ref{th:many}]
It remains to consider $g>0$. Take $B_0=\max(6,\ceil b+3)$ and let $\gamma,J$ be given by Lemma~\ref{lem:selection}. Fix $K\ge128$, to be chosen in terms of $b$. For the hole selected by Lemma~\ref{lem:goodhole}, use range (i) if $z\ge m/512$. Otherwise take
\begin{equation}\label{eq:K}
             C=\min\left(\ceil{K\log m},\floor{\frac{m}{8z}}\right),
             \qquad X=Cz .
\end{equation}
Then $C\ge64$ for large $m$. If the floor is used, $X\ge m/8-z\ge m/16$. If the ceiling is used, $X\ge K\log m$. In either case Lemma~\ref{lem:selection} applies and $C=O_K(\log m)$.

Choose $q$ uniformly from $\Qset_a$ and $\ell$ independently and uniformly modulo $D$. By Lemma~\ref{lem:zero}, the probability of avoiding all failures with $A=sa$ is at least $p_*$. We bound the remaining failures unconditionally.

For $B\ge m/2$, the phases of $wt$ at fixed $q$ run through $B$ equispaced points with uniform multiplicities. An arc of length $2/m$ contains at most $2B/m+1$ of them. The loss is at most $4/m$ per extra, hence at most $4r/m$ in total.

For $B<m/2$, we have $A\le Bm^b$ and \eqref{eq:failure} requires $|s|\le2BC$. Consequently, for large $m$ depending on $b,K$,
\[
                    |A-sa|\le Bm^b+2BCm\le m^{B_0}.
\]
If $A-sa\ne0$, for each fixed $s$ the number of possible $q$ is at most $J$ by \eqref{eq:two}. Each such choice costs a fraction $1/B$ of the translations by \eqref{eq:class}. The total loss for this extra is at most
\[
          \frac{(4BC+1)J}{B|\Qset_a|}
                   \le\frac{5JC}{|\Qset_a|}
                   \le\frac{5J\log X}{\gamma X}.
\]
Let $N_a$ be the number of extras still to be tested after Lemma~\ref{lem:partners}, using $N_a=r$ in range (i). For $r\le\eta_b m/\log m$ we obtain
\[
 \frac{5J N_a\log X}{\gamma X}
 \le
 \begin{cases}
  80J\eta_b/\gamma,& X=m\ \text{or the floor in \eqref{eq:K} is used},\\
  25J/(\gamma K),&\text{the ceiling in \eqref{eq:K} is used}.
 \end{cases}
\]
The second bound uses $N_a\le5z$. First choose $K$ so that $25J/(\gamma K)\le p_*/4$, then choose $\eta_b>0$ with $80J\eta_b/\gamma\le p_*/4$. Finally take $m$ large enough that $4r/m\le p_*/4$ and all earlier estimates hold. The constants $\gamma,J$ were fixed before this choice of $K$.

By subtraction the probability of a strict time is at least $p_*/2$. No independence between the favorable translations and the remaining tests is required. The reduced denominator of \eqref{eq:time} divides $Dq$, so it is at most $2DCm\ll_b Dm\log m$. Together with the case $g=0$ this proves the theorem.
\end{proof}

\section{Dependence on the parameters}\label{sec:end}

Two simple observations delimit the estimates. First, dilation can affect the least denominator even though it preserves the maximum of the minimum distance. If $D_m$ is the largest divisor of $D$ all of whose prime factors divide $m$, then
\[
                           Q(D[m-1])=mD_m .
\]
Indeed, for a reduced time $j/q$ the order of $Dt$ in $\T$ is $q/\gcd(q,D)$. The spacing argument of Lemma~\ref{lem:intervals} requires this order to be $m$, and conversely every point of order $m$ works on $[m-1]$. Comparing valuations at primes dividing $m$ gives $mD_m\mid q$, and $q=mD_m$ realizes the required order. In particular a factor as large as $D$ occurs even with no replacements. This leaves open how the dilation and the logarithmic loss interact.

Second, an unrestricted extra can force arbitrarily large denominators for fixed $m$. Replace $m-1$ by $U=\lcm(1,\ldots,Y)$ for $Y\ge m$. Every denominator at most $Y$ fails at $U$. On the other hand, there is an open interval about $1/(m-1)$ on which the retained speeds are all strict. For large $Y$ this interval contains a rational time with $Ut$ a half-integer. Thus $Y<Q(V)<\infty$.

For a fixed number of replacements greater than one, Proposition~\ref{prop:formula} gives explicit lower constants. Our estimates leave the optimal limit superior at step one undetermined. The single-entry proof uses the divisibility $m\mid w$ whenever $1/m$ fails. With several insertions that argument only identifies one speed among the possible obstructions.


\begin{thebibliography}{99}
\small
\bibitem{A}
A.~Alvarez,
\emph{Tight lonely runner sets near the consecutive speeds},
Palomar registry, \href{https://github.com/Gusanidas/lonely-runner-classification/blob/05bdb432f9f07084948ce632e833b5ee309d1049/Challenge.lean}{PALOMAR-2026-12-13-000014}, v1 (2026).
\href{https://github.com/Gusanidas/lonely-runner-classification/blob/05bdb432f9f07084948ce632e833b5ee309d1049/Reduction/Bridge.lean}{Proof of the classification at commit \texttt{05bdb432}}.

\bibitem{DN}
B.~Dumitru and M.~Nacu,
\emph{The lonely runner conjecture for speeds slightly above twice the number of runners},
\href{https://hexagonmath.org/2612.01658v1}{Hexagon 2612.01658v1} (2026).

\bibitem{GW}
L.~Goddyn and E.~B.~Wong,
\emph{Tight instances of the lonely runner},
Integers \textbf{6} (2006), A38.
\href{https://doi.org/10.5281/zenodo.8275490}{Archived copy}.

\bibitem{DLMF}
F.~W.~J.~Olver et al.\ (eds.),
\emph{NIST Digital Library of Mathematical Functions},
\href{https://dlmf.nist.gov/25.16}{Section 25.16, Mathematical applications}.

\bibitem{PS}
G.~Perarnau and O.~Serra,
\emph{The Lonely Runner Conjecture turns 60},
Comput.\ Sci.\ Rev.\ \textbf{58} (2025), 100798.
\href{https://doi.org/10.1016/j.cosrev.2025.100798}{doi:10.1016/j.cosrev.2025.100798}.

\bibitem{Z}
Y.~Zhang,
\emph{Tight instances of the Lonely Runner Conjecture: one-entry modifications and the growth of speeds},
\href{https://arxiv.org/abs/2608.13599v3}{arXiv:2608.13599v3} (2026).
\end{thebibliography}
\end{document}